\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,top=0.97in,bottom=0.94in,left=1in,right=1in,headheight=14pt,headsep=14pt,footskip=29pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,booktabs}
\definecolor{ink}{HTML}{102E50}
\definecolor{accent}{HTML}{175379}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,pdfauthor={Nicholas Beauchamp},pdftitle={An unbounded gap for signed Littlewood-Offord sums}]{hyperref}
\makeatletter
\def\ps@dossier{\def\@oddhead{\sffamily\footnotesize\color{ink}\textbf{BEAUCHAMP}\ \ / \ \ CONCENTRATION\hfill PREPRINT v2\ \ \textbar\ \ 18 DEC 2026}%
\def\@oddfoot{\sffamily\footnotesize\color{ink}Probability and combinatorics\hfill \thepage}%
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.3ex plus -0.4ex minus -0.2ex}{0.7ex}{\normalfont\large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.7ex plus -0.3ex minus -0.2ex}{0.5ex}{\normalfont\normalsize\bfseries\color{accent}}}
\makeatother
\newcommand{\heading}[1]{{\color{ink}\LARGE\bfseries #1\par}\vspace{2pt}}
\newcommand{\file}[1]{{\small\ttfamily\detokenize{#1}}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\pmset}{\{-1,1\}}
\newcommand{\Pp}{\mathbb P}
\newtheorem{theorem}{Theorem}
\begin{document}
\heading{An unbounded gap for signed Littlewood--Offord sums}
{\large\href{https://orcid.org/0009-0003-4940-3863}{Nicholas Beauchamp}}\hfill {\sffamily\small 18 December 2026}
\par\smallskip
\textbf{Abstract.}
We exhibit a set of seven integers with the following property.
For three independent uniform draws \(X,Y,Z\) from this set,
\(X+Y=2Z\) holds for 17 of the 343 ordered triples, while each
signed sum of the three draws takes any given value at most 16 times.
This disproves Conjecture~1 of Ju\v{s}kevi\v{c}ius and Kurauskas
(arXiv:1912.08770v2). Encoding independent copies as base-256 digits
gives a ratio of \((17/16)^m\) for any positive integer \(m\).
The distribution changes with \(m\) and is the same on both sides
of each comparison.
\par\smallskip{\color{ink}\hrule height 0.55pt}

\section*{1. The question}

For a random vector \(W\) in \(\Z^d\), write
\(q(W)=\max_{k\in\Z^d}\Pp(W=k)\) for its largest point mass.
Let \(X_1,\ldots,X_n\) be independent, identically distributed
random vectors in \(\Z^d\). Ju\v{s}kevi\v{c}ius and Kurauskas
\cite[\S5, Conjecture~1]{jk} conjectured that one can choose signs
\(w\in\pmset^n\) such that
\[
   \Pp\!\left(\sum_{i=1}^n a_iX_i=x\right)
   \le q\!\left(\sum_{i=1}^n w_iX_i\right)
   \qquad
   (a\in(\R\setminus\{0\})^n,\ x\in\R^d).
\]
The same signs must work for every choice of nonzero real coefficients
and every target. The authors prove the comparison for even \(n\)
in Corollary~1(b). We consider \(n=3\) and \(d=1\).

For three independent uniform draws \(X,Y,Z\) from a finite
nonempty set \(B\subset\Z\), put
\[
 M(B)=\Pp(X+Y-2Z=0),\qquad
 S(B)=\max_{w\in\pmset^3}q(w_1X+w_2Y+w_3Z).
\]
Take coefficients \((1,1,-2)\) and target zero in the conjecture.
The left side is the probability that \(Z\) is the midpoint of \(X\)
and \(Y\). The right side is at most \(S(B)\), since we maximize over
all signs and targets in defining \(S\). Thus the conjecture would
imply \(M(B)\le S(B)\) for every such \(B\).

\begin{theorem}\label{thm}
Let \(A=\{0,4,8,15,16,17,30\}\). For every integer \(m\ge1\) let
\[
 B_m=\left\{\sum_{j=0}^{m-1}256^j d_j:\ d_0,\ldots,d_{m-1}\in A\right\}.
\]
Then \(|B_m|=7^m\) and
\[
 \boxed{\quad M(B_m)=\left(\frac{17}{343}\right)^m,\qquad
 S(B_m)=\left(\frac{16}{343}\right)^m.\quad}
\]
The signed sum \(X+Y-Z\) attains the maximum at zero for every \(m\).
\end{theorem}

For \(m=1\) we have \(B_1=A\) and \(M(A)>S(A)\). As \(m\) grows,
both probabilities tend to zero, while their ratio \((17/16)^m\)
tends to infinity. Thus no constant factor suffices, even if the
signs are chosen after the coefficients.

\section*{2. Counting triples on the seven-element set}

Fixing \(Z=z\) reduces each count to a count of pairs. For example,
when \(z=4\), the pairs \((0,8),(4,4),(8,0)\) all have midpoint \(z\).
Write \(R(s)=\#\{(x,y)\in A^2:x+y=s\}\).
\newpage
The 21 pairs with \(x<y\) give distinct sums
\[
 4,\ 8,\ 12,\ 15,\ 16,\ 17,\ 19,\ 20,\ 21,\ 23,\ 24,\
 25,\ 30,\ 31,\ 32,\ 33,\ 34,\ 38,\ 45,\ 46,\ 47.
\]
Each occurs twice among ordered pairs. The seven diagonal pairs
contribute one each at \(0,8,16,30,32,34,60\). Five of these values
also appear in the list above. Thus \(R(s)=3\) on \(T=\{8,16,30,32,34\}\)
and \(R(s)\le2\) elsewhere. In particular
\[
 343M(A)=\sum_{z\in A}R(2z)=5\cdot3+2\cdot1=17.
\]

Permuting the draws preserves their joint law, and negating every
sign reverses the target. Thus it suffices to count triples with
\(X+Y-Z=t\) or \(X+Y+Z=t\). Write \(N_-(t)\) and \(N_+(t)\) for the
respective counts. Each is a sum of seven values of \(R\), one per
choice of \(z\). At least three arguments must lie in \(T\) to exceed
16, since \(2\cdot3+5\cdot2=16\).

For \(N_-\), a pair sum \(s\in T\) contributes when \(t=s-z\).
For \(N_+\), the test is \(t=s+z\). Thus we need only examine targets
appearing at least three times in one column of the table, where
\(z\) runs through \(A\) in increasing order.

\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}rll@{}}
\toprule
\(s\in T\) & \(N_-(t)=\sum_{z\in A}R(t+z)\) & \(N_+(t)=\sum_{z\in A}R(t-z)\)\\
 & Targets \(t=s-z\) & Targets \(t=s+z\)\\
\midrule
8  & \(8,4,\mathbf0,-7,-8,-9,-22\) & \(8,12,16,23,24,25,\mathbf{38}\)\\
16 & \(16,12,8,1,\mathbf0,-1,-14\)& \(16,20,24,31,32,33,46\)\\
30 & \(30,26,22,15,14,13,\mathbf0\)& \(30,34,\mathbf{38},45,46,47,60\)\\
32 & \(32,28,24,17,16,15,2\)& \(32,36,40,47,48,49,62\)\\
34 & \(34,30,26,19,18,17,4\)& \(34,\mathbf{38},42,49,50,51,64\)\\
\bottomrule
\end{tabular}
\end{center}

Only \(0\) in the difference column and \(38\) in the sum column
occur three times, and no target occurs more often. Substitution gives
\[
 \begin{aligned}
 N_-(0)&=1+2+3+2+3+2+3=16,\\
 N_+(38)&=2+3+3+2+0+2+3=15.
 \end{aligned}
\]
Thus \(343S(A)=16\), proving Theorem~\ref{thm} for \(m=1\).

\section*{3. Why the counts multiply}

A signed sum of three digits from \(A\) lies in \([-90,90]\).
The midpoint expression \(x+y-2z\) lies in \([-60,60]\).
In either case, two output digits differ by at most 180, so they
must agree if they are congruent modulo 256.

For \(E(v)=\sum_{j=0}^{m-1}256^j v_j\), this proves injectivity on
\([-90,90]^m\cap\Z^m\). Reduce \(E(v)\) modulo 256 to recover
\(v_0\), subtract \(v_0\), divide by 256 and repeat. In particular,
\(E\) maps \(A^m\) bijectively to \(B_m\), so \(|B_m|=7^m\).

Draw three independent uniform words from \(A^m\) and apply \(E\)
to each. For either the midpoint form or a fixed signed sum, linearity
gives the result \(E(v)\), where \(v_j\) is the output on the digits
at position \(j\). Thus each attainable target fixes all output digits.

For two digits, a midpoint requires zero in both positions, giving
\(17^2=289\) triples. Each signed target has at most \(16^2=256\)
triples. In general, the \(m\) independent positions give \(17^m\)
midpoint triples and at most \(16^m\) triples for any signed target.
The sum \(X+Y-Z\) attains the bound at zero, with 16 choices in
each position. Dividing by the \(343^m\) equally likely triples proves
Theorem~\ref{thm}.\hfill\(\square\)

\section*{4. Scope of the comparison}

Conjecture~1 keeps the law of the summands fixed on both sides.
Conjecture~2 in~\cite{jk} and Conjecture~1.3 in~\cite{k} compare
with reference variables specified by bounds on concentration.
Our counterexample does not resolve those questions.
Marsiglietti and Melbourne~\cite[Theorem~3.1]{mm} prove that for
independent, finitely supported log-concave integer variables,
a signed sum majorizes the sum with any given nonzero real coefficients.
Their definition requires interval support. The gaps in \(A\)
exclude that hypothesis.

We fix three draws and vary the law. The result gives no conclusion
for a fixed law as the number of draws grows. We make no claim that
seven is the smallest possible support or that the midpoint form
is optimal over all real coefficients for \(A\).

\section*{5. Formalization and verification}

In the \href{https://github.com/OneMoreCupOfCoffee/signed-sums/releases/tag/v2}{Lean~4 supplement},
\file{Review.question} in \file{odd/review/Question.lean} states the
consequence of Conjecture~1 for three independent, identically distributed
integer variables, with real coefficients and a real target.
The definition uses the supremum over integer targets, which is attained
for the finite laws here. In \file{odd/review/Seal.lean},
\file{Review.certified} proves the negation of \file{Review.question}.
Section~1 explains how this special case relates to the original conjecture.

The formal proof checks every integer target in range and excludes
the rest by bounds on the summands. Separate counting scripts
reproduce the calculation independently of the Lean proof.

In \file{odd/powers/Unbounded.lean}, the lemmas \file{mid},
\file{best} and \file{ceiling} in the namespace \file{OddPower} give the midpoint probability, the
attained signed probability and the upper bound for all signs at
each length. In \file{odd/powers/Joint.lean}, \file{Review.both}
combines the refutation with a result for every natural multiplier
\(C\). Taking \(m=16C+1\) gives \((17/16)^m\ge 1+m/16>C\).
For any real multiplier we may choose a larger natural number.

The local Lean 4.34.0 build recorded 14 project modules and 61 reports
on axiom dependencies. Nanoda checked 22,057 declarations in the
combined export with only propositional extensionality, classical
choice and quotient soundness permitted. The supplement includes
reproduction instructions. Independent reproduction, specialist
assessment and priority remain open.

\section*{Contributions and use of AI}

Nicholas Beauchamp directed the investigation of which relationships
survive order-based representations and requested formal verification.
OpenAI Codex identified the conjecture, searched for examples, developed
the construction, its amplification and the proofs, wrote the Lean and
Python code, surveyed the literature and drafted and revised the text.
Exploratory computations guided the choice of the seven integers.

\end{document}